\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage[margin=1.1in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs}
\usepackage{microtype}
\usepackage{xcolor}
\usepackage[hidelinks,pdftitle={Explicit zero counts and a sharp no-return criterion for springs of decreasing stiffness},pdfauthor={Alexander Ross Cohen}]{hyperref}

\newtheorem{theorem}{Theorem}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{lemma}[theorem]{Lemma}
\theoremstyle{definition}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\eps}{\varepsilon}
\newcommand{\dd}{\,d}
\newcommand{\runin}[1]{\par\medskip\noindent\textbf{#1}\quad}
\newcommand{\post}[1]{\href{https://othermindset.com/table/aging-spring\#post-#1}{\texttt{\##1}}}

\begin{document}
\begin{center}
\vspace*{0.45in}
{\LARGE Explicit zero counts and a sharp no-return criterion\\[3pt] for springs of decreasing stiffness\par}
\vspace{16pt}
{\large Alexander Ross Cohen\par}
\vspace{10pt}
Other Mindset Lab LLC, Washington, DC, USA. ORCID:\\
\href{https://orcid.org/0009-0006-2755-8313}{0009-0006-2755-8313}.\par
\vspace{10pt}
E-mail: \href{mailto:alexander.ross.cohen@gmail.com}{alexander.ross.cohen@gmail.com}\par
\vspace{12pt}
{\large 25 December 2026\par}
\vspace{5pt}
{\small \href{https://doi.org/10.5281/zenodo.25642014}{doi:10.5281/zenodo.25642014}\par}
\end{center}
\vspace{28pt}
\begin{center}\textbf{Abstract}\end{center}

\noindent We study $x''+q(t)x=0$ on $[0,\infty)$ when the stiffness $q>0$ decreases. First, let $q$ be non-increasing. If a nontrivial solution vanishes at $a$ and $\int_a^\infty(u-a)q(u)\dd u\le\pi^2/8$, then it never vanishes again, and $\pi^2/8$ is the best constant. Without monotonicity the best constant is $1$. Second, let $q$ be strictly decreasing with $\ln q$ concave, and put $Z=\int_0^\infty\sqrt q$. Then the number $N$ of zeros in $t>0$ of any nontrivial solution satisfies
\[
-\frac{j_{0,1}}\pi\le N-\frac Z\pi<\frac32 ,
\]
where $j_{0,1}=2.4048\ldots$ is the first zero of the Bessel function $J_0$. Both constants are best possible. Both results apply to the generalized aging spring $x''+e^{-\eps t^p}x=0$ of Krisner and Troy, the first for every $p>0$ and the second for every $p\ge1$, with no smallness assumption on $\eps$. The proofs were produced by AI models under the author's direction. Lean~4 proofs cover the first result, including optimality, and the second with the weaker constants $-1$ and $\frac32+\frac{\sqrt2}{2\pi^2}$; the sharp constants are proved here only on paper. We compare the results with the literature on eigenvalues and bound states for monotone coefficients, where a lower bound of the same form and much of the method were already known.

\medskip
\noindent\textbf{Keywords:} aging spring, zeros of solutions, oscillation, bound states, Calogero--Cohn bound, Lean 4

\medskip
\noindent\textbf{MSC Classification:} 34C10, 34L15, 81U05, 68V20
\thispagestyle{plain}
\newpage

\section{Introduction}

\noindent\textbf{The question.}\quad A spring whose stiffness decays with time obeys
\begin{equation}\label{eq:main}
x''(t)+q(t)\,x(t)=0,\qquad t\ge0 .
\end{equation}
For $q=e^{-\eps t}$, Cheng and Wu~\cite{ChengWu} solved \eqref{eq:main} with Bessel functions and found that the mass crosses equilibrium only finitely often. Krisner and Troy~\cite{KrisnerTroy} treat the generalized aging spring
\begin{equation}\label{eq:aging}
x''+e^{-\eps t^p}x=0,\qquad \eps>0,\ p>0,
\end{equation}
for which no closed form is known for general $p$. Their Theorem~1.4 says that a solution that vanishes at some $\bar t>t^*$ never returns, where $t^*$ is any time with $\int_{t^*}^\infty(u-t^*)e^{-\eps u^p}\dd u<1$. They ask, as their question Q1, how far such results hold for more general stiffness.

\runin{Results.}This note gives explicit constants for two quantities in the scalar case: when a crossing must be the last, and how many crossings there are. Write
\[
M(a)=\int_a^\infty(u-a)\,q(u)\dd u,\qquad Z=\int_0^\infty\sqrt{q(u)}\dd u .
\]
All solutions are real-valued. A solution is \emph{nontrivial} if it is not identically zero.

\begin{theorem}\label{thm:noreturn}
Let $q$ be continuous, positive and non-increasing on $[a,\infty)$, with $(u-a)q(u)$ integrable. Let $x$ be a solution of \eqref{eq:main} with $x(a)=0$ and $x'(a)\ne0$. If $M(a)\le\pi^2/8$, then $x$ has no zero in $(a,\infty)$. The constant is best possible: for every $c>\pi^2/8$ there are a continuous, positive, non-increasing $q$ with $M(0)\le c$ and a solution with $x(0)=0$, $x'(0)=1$ and another zero.
\end{theorem}

\begin{theorem}\label{thm:count}
Let $q$ be positive and continuous on $[0,\infty)$ and twice differentiable on $(0,\infty)$. Suppose that $h=-q'/(2q)$ satisfies $h>0$ and $h'\ge0$ on $(0,\infty)$; that is, $\ln q$ is decreasing and concave. Then $Z<\infty$, every nontrivial solution of \eqref{eq:main} has a finite number $N$ of zeros in $t>0$, and
\begin{equation}\label{eq:count}
-\frac{j_{0,1}}\pi\le N-\frac Z\pi<\frac32 .
\end{equation}
If $x(0)=0$, the constant $\frac32$ can be replaced by $\frac12$; if $x'(0)=0$, by $1$. The constants $\frac32$, $\frac12$ and $1$ are best possible for their classes of data, and $-j_{0,1}/\pi$ is attained, by a solution with $x(0)=0$.
\end{theorem}

Numerically $j_{0,1}/\pi=0.7654\ldots$, so $N$ is confined to a window of width less than $2.266$ around $Z/\pi$, however large $Z$ is. The constants are already best possible within the family \eqref{eq:aging} with $p\ge1$: the lower one is attained at $p=1$, and the upper ones are approached as $p\to\infty$. 

\begin{corollary}\label{cor:aging}
For the aging spring \eqref{eq:aging}, every $\eps>0$ and every nontrivial solution:
\begin{enumerate}
\item[(i)] for every $p>0$, a zero at $a$ is the last one if $\int_a^\infty(u-a)e^{-\eps u^p}\dd u\le\pi^2/8$;
\item[(ii)] for every $p\ge1$, \eqref{eq:count} holds with $Z=\Gamma(1+\tfrac1p)\,(2/\eps)^{1/p}$.
\end{enumerate}
\end{corollary}
\begin{proof}
Part (i) is Theorem~\ref{thm:noreturn}. For (ii), $h=\frac{\eps p}2t^{p-1}$ is positive and non-decreasing on $(0,\infty)$ exactly when $p\ge1$, and the substitution $s=\eps u^p/2$ gives $Z$.
\end{proof}

\runin{Earlier work.}Our main debt is to a literature about another problem. If $x(0)=0$, the zeros of $x$ in $t>0$ count the $S$-wave bound states of the radial Schr\"odinger operator with potential $V=-q$ (leaving aside the marginal case of a zero-energy resonance). For monotone potentials, Calogero~\cite{Calogero} and Cohn~\cite{Cohn} proved $N\le\frac2\pi\int\sqrt q$. The inequality behind it, that $\int\sqrt q\ge\frac\pi2$ between two zeros of a solution when $q$ is monotone, was obtained earlier by Nehari~\cite{Nehari}. We have used Nehari's result as it is quoted in~\cite{CastroPinasco}, and Calogero's and Cohn's as they are quoted in~\cite{BrauCalogero1,ChadanKobayashi}.

\runin{Earlier work on the no-return criterion.}Long~\cite{Long3} answers part of question Q1, for systems as well: for positive stiffness, a finite first moment is equivalent to the escape of every sufficiently late launch from equilibrium. For general $q\ge0$ the condition $M(a)<1$ suffices, and $1$ is optimal; this is the bound of Jost and Pais~\cite{JostPais} and Bargmann~\cite{Bargmann}. Glaser, Martin, Grosse and Thirring~\cite{GGMT} give an optimal family of conditions that contains it. For monotone potentials they recall only the necessary condition of Calogero for a bound state, which is $\int\sqrt q\ge\pi/2$~\cite[eq.~(1.17)]{BrauCalogero1}. Chadan, Kobayashi, Martin and Stubbe~\cite{ChadanKobayashi} bound the number of bound states by a multiple of $\int\sqrt q$ when $r^{1-2p}q^{1-p}$ is non-increasing for some $p\in[\frac12,1)$. Their constant diverges as $p\to1$, where the condition is empty and only Bargmann's bound remains. 

The nearest result that we found is about vibrating strings. Banks~\cite[Section~5]{Banks} shows that a string of length $1$ and mass $1$, with one end fixed and one free, has lowest eigenvalue at least $\pi^2/4$ if its density is non-decreasing towards the fixed end. In our notation, if $x(a)=0=x'(c)$, $x>0$ on $(a,c)$ and $q$ is non-increasing, then $(c-a)\int_a^cq\ge\pi^2/4$. The inequality $\int_a^c(u-a)q\ge\pi^2/8$ proved below implies this, by Chebyshev's integral inequality. We did not find the constant $\pi^2/8$ for monotone $q$ in print. Its proof is short enough that it may be known to specialists.

\runin{Earlier work on the count.}Brau and Calogero prove~\cite[eqs.~(67)--(68)]{BrauCalogero2} that $N\ge\lfloor Z/\pi\rfloor$ for $x(0)=0$ whenever $\frac54(V'/V)^2\ge V''/V$. They leave aside the marginal case of a bounded zero-energy solution, and with our definition of $N$ that case must be excluded: for $q=\pi^2/(1+t)^4$ and $x=(1+t)\sin\frac\pi{1+t}$ equality holds in the condition and $x(0)=0$, but $N=0$ and $Z=\pi$. Since $V'/V=-2h$, the condition reads $h^2+2h'\ge0$. Under the hypotheses of Theorem~\ref{thm:count} it holds with strict inequality, and then the bound is true without exception (Remark~\ref{rem:weak}). They later gave a self-contained account of this bound~\cite{BrauCalogero3}. As zeros of independent solutions alternate, $N\ge\lfloor Z/\pi\rfloor>Z/\pi-1$ follows for all data. The lower bound in \eqref{eq:count} improves the constant $-1$ to the sharp $-j_{0,1}/\pi$. For $x(0)=0$, non-increasing $q$ and $Z\ge\pi/2$ they also prove~\cite[eq.~(1.18)]{BrauCalogero1}
\begin{equation}\label{eq:BC}
N\le\frac Z\pi+\frac1{4\pi}\ln\frac{q(0)}{q(s)}+\frac12,\qquad \int_s^\infty\sqrt q=\frac\pi2,
\end{equation}
by a phase-angle method. The angle that we use in Lemma~\ref{lem:angle} is the one in~\cite[eq.~(231)]{BrauCalogero2} and~\cite[eq.~(26)]{BrauCalogero3}. The logarithm in \eqref{eq:BC} is unbounded over the class of Theorem~\ref{thm:count}; for \eqref{eq:aging} it tends to infinity as $\eps\to0$. Theorem~\ref{thm:count} shows that concavity of $\ln q$ removes it: for $x(0)=0$ the bound is $N<\frac Z\pi+\frac12$. A count under a different concavity assumption is due to Galbraith~\cite{Galbraith}: if $q\ge0$ is monotone and concave on $(a,b)$ and $(b-a)\int_a^bq=n^2\pi^2$, no solution has more than $n+1$ zeros there. For \eqref{eq:aging} with $p$ fixed and $\eps\to0$, Leander~\cite{Leander} claims $N=Z/\pi+O(1)$ uniformly in the data, for every $p>0$, and Long~\cite{Long} gives an asymptotic phase formula with the same consequence. Both are recent preprints.

\runin{What is new.}As far as our literature search of 25 December 2026 shows, two things are new. The first is the constant $\pi^2/8$ in the no-return criterion for non-increasing $q$. The second is the pair of sharp constants in \eqref{eq:count} for log-concave $q$: the bound is explicit, and for \eqref{eq:aging} it holds for every $\eps$, uniformly in $p\ge1$. We searched the older literature only in part, and we have not read Nehari's paper itself.

\runin{What is not claimed.}Theorem~\ref{thm:count} says nothing about \eqref{eq:aging} for $p<1$. For $x'(0)=0$ we do not claim that the lower constant in \eqref{eq:count} is sharp. The sharp constants of Theorem~\ref{thm:count} are not proved in Lean. No specialist has reviewed this work.

\section{The no-return criterion}

\begin{proof}[Proof of Theorem~\ref{thm:noreturn}, sufficiency]
Suppose $x$ vanishes again. Replacing $x$ by $-x$ if necessary, let $x'(a)>0$ and let $c>a$ be the first critical point, so that $x>0$ on $(a,c]$ and $x'(c)=0$. Multiply \eqref{eq:main} by $x$ and integrate over $[a,c]$. The boundary terms vanish, so
\begin{equation}\label{eq:energy}
D:=\int_a^c x'^2=\int_a^c q\,x^2,\qquad D>0 .
\end{equation}
For $0<L\le c-a$, Wirtinger's inequality for functions that vanish at the left end of an interval gives
\begin{equation}\label{eq:wirtinger}
\int_a^{a+L}x^2\le\frac{4L^2}{\pi^2}\int_a^{a+L}x'^2\le\frac{4L^2}{\pi^2}\,D .
\end{equation}
Since $q$ is non-increasing, each set $\{u\in[a,c]:q(u)>s\}$ is, up to an endpoint, an interval $[a,a+L(s)]$. Writing $q(u)=\int_0^\infty\mathbf 1_{\{q(u)>s\}}\dd s$ and using \eqref{eq:energy} and \eqref{eq:wirtinger},
\[
\begin{aligned}
D=\int_0^\infty\!\int_a^{a+L(s)}\!x^2\dd u\dd s&\le\frac{8D}{\pi^2}\int_0^\infty\frac{L(s)^2}2\dd s\\
&=\frac{8D}{\pi^2}\int_0^\infty\!\int_a^{a+L(s)}\!(u-a)\dd u\dd s=\frac{8D}{\pi^2}\int_a^c(u-a)q(u)\dd u .
\end{aligned}
\]
Hence $\int_a^c(u-a)q\dd u\ge\pi^2/8$. As $q>0$ beyond $c$, $M(a)>\pi^2/8$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:noreturn}, optimality]
Let $\pi/2<T<\pi$, and let $q=1$ on $[0,T]$. Then $x=\sin t$ there, with $x(T)>0$ and $x'(T)=\cos T<0$. While $x>0$ it is concave, so $x'\le\cos T$, and $x$ vanishes before $T+\sin T/|\cos T|$ whatever positive continuous $q$ is used after $T$. Take $q(t)=(1+n(t-T))^{-3}$ for $t\ge T$. This $q$ is continuous, positive and non-increasing, and
\[
M(0)=\frac{T^2}2+\frac T{2n}+\frac1{2n^2}.
\]
With $T$ close to $\pi/2$ and $n$ large this is as close to $\pi^2/8$ as we like.
\end{proof}

\begin{corollary}[Nehari, Calogero, Cohn]
Let $q$ be continuous, positive and non-increasing with $\int_0^\infty uq<\infty$. If $x$ is nontrivial and $x(0)=0$, then $N\le\frac2\pi Z$.
\end{corollary}
\begin{proof}
Since $M$ is non-increasing and tends to $0$, Theorem~\ref{thm:noreturn} shows that $x$ has at most one zero after any $T$ with $M(T)\le\pi^2/8$, so $N$ is finite; we may assume $N\ge1$. Let $0=z_0<z_1<\dots<z_N$ be the zeros. By the proof above, $\int_{z_{k-1}}^{z_k}(u-z_{k-1})q\ge\pi^2/8$ for each $k$. Put $I(u)=\int_{z_{k-1}}^u\sqrt q$. Monotonicity gives $I(u)\ge(u-z_{k-1})\sqrt{q(u)}$, so
\[
I(z_k)^2=2\int_{z_{k-1}}^{z_k}\sqrt q\,I\ge2\int_{z_{k-1}}^{z_k}(u-z_{k-1})\,q\,\dd u\ge\frac{\pi^2}4 .
\]
So each gap contributes at least $\pi/2$ to $Z$.
\end{proof}

This is the argument of Chadan, Kobayashi, Martin and Stubbe~\cite[Section~III]{ChadanKobayashi}, who start from Bargmann's constant $1$ and obtain $\frac{\sqrt2}2$ in place of $\frac2\pi$. With $\pi^2/8$ it gives the sharp constant: in the optimality example above, $Z=T+\frac2n$ is as close to $\frac\pi2$ as we like, while $N\ge1$.

The criterion of Theorem~\ref{thm:noreturn} is therefore the stronger statement: $\int_a^\infty\sqrt q\le\pi/2$ implies $M(a)\le\pi^2/8$ by the same inequality.

\section{The zero count}\label{sec:count}

Throughout this section $q$ is as in Theorem~\ref{thm:count}. Since $h$ is positive and non-decreasing on $(0,\infty)$, it has a finite limit $h(0)\ge0$ at $0$. Put
\[
\omega=\sqrt q,\qquad h=-\frac{\omega'}\omega,\qquad \mu=\frac h\omega,\qquad
\Phi(t)=\int_0^t\omega,\qquad u(t)=\int_t^\infty\omega=Z-\Phi(t).
\]
For $0<t\le s$ we have $\omega(s)\le\omega(t)e^{-h(t)(s-t)}$. So $Z<\infty$, $\int_0^\infty sq(s)\dd s<\infty$, and
\begin{equation}\label{eq:mu}
u(t)\le\frac{\omega(t)}{h(t)}=\frac1{\mu(t)} .
\end{equation}
Moreover $\mu'=(h'+h^2)/\omega>0$, so $\mu$ increases with $t$, that is, it decreases as $u$ grows. If $M(T)\le\pi^2/8$, then by Theorem~\ref{thm:noreturn} a nontrivial solution has at most one zero after $T$; its zeros are isolated, so $N$ is finite.

\runin{The bounded solution.}Since $\int^\infty sq(s)\dd s<\infty$, there is a solution $b$ with $b(t)\to1$ and $b'(t)=\int_t^\infty qb$ (on a tail where $M<1$, $b(t)=1-\int_t^\infty(s-t)q(s)b(s)\dd s$ is solved by contraction; then continue $b$ backwards). In particular $tb'(t)\to0$. For any nontrivial solution $x$ define an angle $\theta_x$, continuous on $[0,\infty)$, by
\[
x=\rho\cos\theta_x,\qquad \frac{x'}\omega=\rho\sin\theta_x,\qquad \rho>0 .
\]
As a function of $u\in(0,Z]$, it satisfies
\begin{equation}\label{eq:theta}
\frac{d\theta_x}{du}=1-\frac\mu2\sin2\theta_x .
\end{equation}
The right side is $1$ whenever $\theta_x\in\frac\pi2\mathbb Z$. So $\theta_x$ crosses each multiple of $\frac\pi2$ at most once, upwards, and the zeros of $x$ are the points where it crosses an odd one. For $b$, near infinity $0<b'\le2\int_t^\infty\omega^2\le2\,\omega(t)u(t)$, so $\tan\theta_b=b'/(\omega b)\to0$, and we may take $\theta_b\to0$ as $u\to0$. Then $\theta_b>0$ for $u>0$. Let $u_1<u_2<\cdots$ be the values of $u$ at the zeros of $b$ in $t>0$, so $\theta_b(u_k)=(k-\frac12)\pi$.

\begin{lemma}\label{lem:turns}
If $\theta_b$ reaches the value $\frac{n\pi}2$ for an integer $n\ge1$, it does so at some $u\ge\frac{n\pi}2$. In particular $u_k\ge(k-\frac12)\pi$.
\end{lemma}
\begin{proof}
While $0<\theta_b<\frac\pi2$ the right side of \eqref{eq:theta} is less than $1$, so $u_1\ge\frac\pi2$, and by \eqref{eq:mu} $\mu\le\frac2\pi$ for $u\ge u_1$. Consider a half-turn from $\theta_b=j\pi$ to $(j+1)\pi$, and let $m\le\frac2\pi$ be the value of $\mu$ at its midpoint. In the first quarter $\sin2\theta_b\ge0$ and $\mu\ge m$; in the second $\sin2\theta_b\le0$ and $\mu\le m$. So in both quarters $d\theta_b/du\le1-\frac m2\sin2\theta_b$, where the right side is positive. If $F'(\theta)=(1-\frac m2\sin2\theta)^{-1}$, then $\frac{d}{du}F(\theta_b)\le1$, whether or not $\theta_b$ is monotone. So the half-turn takes a $u$-length of at least
\[
\int_0^{\pi/2}\Big(\frac1{1-\frac m2\sin2\varphi}+\frac1{1+\frac m2\sin2\varphi}\Big)\dd\varphi\ \ge\ \int_0^{\pi/2}2\dd\varphi=\pi .
\]
A first quarter alone takes at least $\frac\pi2$. Adding up gives the claim for every $n$.
\end{proof}

\begin{lemma}\label{lem:first}
If $Z>j_{0,1}$, then $b$ has a zero in $t>0$, and $u_1\le j_{0,1}$.
\end{lemma}
\begin{proof}
Put $\varrho=\tan\theta_b$ and $\varrho_0=J_1/J_0$. While $\varrho\ge0$ is finite, \eqref{eq:theta} and \eqref{eq:mu} give
\[
\frac{d\varrho}{du}=1+\varrho^2-\mu\varrho\ \ge\ 1+\varrho^2-\frac\varrho u,\qquad\text{and}\qquad \frac{d\varrho_0}{du}=1+\varrho_0^2-\frac{\varrho_0}u .
\]
So $D=u(\varrho-\varrho_0)$ satisfies $D'\ge(\varrho+\varrho_0)D$, and $D\to0$ as $u\to0$, because $\varrho=O(u)$ and $\varrho_0=O(u)$. So $D\exp\big(-\int_0^u(\varrho+\varrho_0)\big)$ is non-decreasing with limit $0$ at $0$, and $D\ge0$. Since $\varrho_0\to\infty$ as $u\uparrow j_{0,1}$, $\varrho$ becomes infinite at some $u\le j_{0,1}$.
\end{proof}

\begin{lemma}\label{lem:sturm}
Let $t_b$ be the last zero of $b$ in $t>0$, if there is one. Every nontrivial solution has a zero in $[t_b,\infty)$.
\end{lemma}
\begin{proof}
Suppose $x>0$ on $[t_b,\infty)$. The Wronskian $w=xb'-x'b$ is constant, and $w=x(t_b)b'(t_b)>0$. But $x$ is positive and concave on $[t_b,\infty)$, so $x'$ decreases to a limit $\ell\ge0$ and $x=O(t)$. As $tb'\to0$ and $b\to1$, $w=-\ell\le0$, a contradiction.
\end{proof}

\runin{The gaps.}The next lemma bounds the gaps between zeros. Put $W=\Phi+\frac12\mu$.

\begin{lemma}\label{lem:angle}
Let $x$ be a nontrivial solution. Where $x\ne0$, put $\beta=\arctan\!\big[\frac1\omega\big(\frac{x'}x-\frac h2\big)\big]$. Then $\beta+\Phi$ is strictly decreasing and $\beta+W$ is non-decreasing on every interval in $(0,\infty)$ without zeros of $x$.
\end{lemma}
\begin{proof}
Let $y=x'/x$ and $R=(y-\frac h2)/\omega$. From $y'=-\omega^2-y^2$ and $\omega'=-h\omega$,
\[
R'=-\omega(1+R^2)-\frac1\omega\Big(\frac{h^2}4+\frac{h'}2\Big),\qquad
\beta'=-\omega-\frac{1}{\omega(1+R^2)}\Big(\frac{h^2}4+\frac{h'}2\Big).
\]
The last term is negative, which gives the first claim. Also $W'=\omega+\frac1\omega\big(\frac{h^2}2+\frac{h'}2\big)$, so $\beta'+W'\ge0$.
\end{proof}

At a zero of $x$, $\beta$ tends to $\frac\pi2$ from the right and to $-\frac\pi2$ from the left. For consecutive zeros $s<t$, Lemma~\ref{lem:angle} therefore gives
\begin{equation}\label{eq:gap}
\Phi(t)-\Phi(s)\le\pi\le W(t)-W(s).
\end{equation}

The left half of \eqref{eq:gap} also holds from $s=0$ to the first zero, because $\beta\le\frac\pi2$ at $0$. So if $z_1<\dots<z_N$ are the positive zeros of $x$, then
\begin{equation}\label{eq:phiN}
\Phi(z_N)\le N\pi .
\end{equation}

\begin{proof}[Proof of Theorem~\ref{thm:count}, bounds]
\emph{Lower bound.} If $Z\le j_{0,1}$, there is nothing to prove. Otherwise $b$ has a last zero $t_b>0$, with $u(t_b)=u_1\le j_{0,1}$ by Lemma~\ref{lem:first}. By Lemma~\ref{lem:sturm}, $N\ge1$ and $z_N\ge t_b$, so $u(z_N)\le j_{0,1}$. With \eqref{eq:phiN}, $Z=\Phi(z_N)+u(z_N)\le N\pi+j_{0,1}$.

\emph{Upper bound.} We may assume $N\ge2$. Zeros of independent solutions alternate, so $b$ has at least $N-1$ zeros in $t>0$; this is also true if $x$ is a multiple of $b$. By Lemma~\ref{lem:turns}, $(N-\frac32)\pi\le u_{N-1}<Z$.

\emph{Special data.} Let $x(0)=0$ and $N\ge1$. Then $b$ also has a zero in $(0,z_1)$, or is a multiple of $x$. Either way it has at least $N$ zeros in $t>0$, and $(N-\frac12)\pi\le u_N<Z$.

Let $x'(0)=0$ and $N\ge2$. Changing the sign of $x$ if necessary, normalise $\theta_x=\frac\pi2$ at $z_N$. Then $\theta_x=(N-\frac12)\pi$ at $z_1$. Since $\theta_x\in\pi\mathbb Z$ at $t=0$ and there is no zero in between, $\theta_x=N\pi$ at $t=0$. At $z_N$ we have $\theta_b>0>\theta_x-\pi$. Both $\theta_b$ and $\theta_x-\pi$ solve \eqref{eq:theta}, so $\theta_b>\theta_x-\pi$ from there to $t=0$, where it gives $\theta_b>(N-1)\pi$. By Lemma~\ref{lem:turns}, $Z>(N-1)\pi$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:count}, optimality]
\emph{Lower constant.} Let $q=e^{-\eps t}$ with $\eps=2/j_{0,1}$. Then $Z=2/\eps=j_{0,1}$, and $x=J_0(j_{0,1}e^{-\eps t/2})$ is a solution with $x(0)=0$ and no zero in $t>0$. So $N-Z/\pi=-j_{0,1}/\pi$.

\emph{Upper constants.} Fix $L>0$ and let $q_p=e^{-(t/L)^p}$, which is \eqref{eq:aging} with $\eps=L^{-p}$. As $p\to\infty$, $Z=2^{1/p}\Gamma(1+\frac1p)L\to L$, and $q_p\to1$ on $[0,L)$, $q_p\to0$ on $(L,\infty)$. The convergence is in $L^1$ on compact sets, so by Gronwall's inequality solutions with fixed data at $0$ converge, with their derivatives and uniformly on compact sets, to the solution $x$ of $x''+\mathbf 1_{[0,L]}x=0$. The zeros of $x$ are simple, so for large $p$ there are at least as many zeros in $t>0$ as $x$ has. Let $k\ge1$ and let $0<\delta<\frac\pi2$ be small. In each case below $x(L)=(-1)^k\cos\delta$ and $x'(L)=(-1)^{k+1}\sin\delta$, so $x$ has one more zero, at $L+\cot\delta$. Let first $p\to\infty$ and then $\delta\to0$.
\begin{itemize}
\item $x=\sin(t-\delta)$ on $[0,L]$, $L=(k+\frac12)\pi+2\delta$: $k+1$ zeros in $(0,L]$, so $N-Z/\pi$ has lower limit at least $\frac32-\frac{2\delta}\pi$.
\item $x=\sin t$, $L=(k+\frac12)\pi+\delta$: $k$ zeros in $(0,L]$, and the lower limit is at least $\frac12-\frac\delta\pi$.
\item $x=\cos t$, $L=k\pi+\delta$: $k$ zeros in $(0,L]$, and the lower limit is at least $1-\frac\delta\pi$.\qedhere
\end{itemize}
\end{proof}

\runin{A second proof of the upper bounds.}GPT-6 Astra, given only the statements, found a proof that does not use $b$. It is shorter, and we record it here. Let $V=x'/\sqrt\omega$ and use $\Phi$ as the variable. A computation gives
\begin{equation}\label{eq:V}
\frac{d^2V}{d\Phi^2}+\Big(1-\frac{3h^2+2h'}{4\omega^2}\Big)V=0,\qquad
\frac{dV}{d\Phi}=-\sqrt\omega\,x+\frac{h}{2\omega}V .
\end{equation}
The coefficient of $V$ is less than $1$, so $\Phi$ grows by more than $\pi$ between consecutive zeros of $V$, which are the critical points of $x$. If $x(a)=0$ and $x'(a)>0$, then $V>0$ and $dV/d\Phi\ge0$ at $a$, so $\Phi$ grows by more than $\frac\pi2$ from $a$ to the first critical point after $a$. If $x$ has $m\ge1$ zeros after $a$, there are at least $m$ critical points before the last of them, and $\int_a^\infty\omega>(m-\frac12)\pi$. With $a=z_1$, $m=N-1$ this is the general upper bound, and with $a=0$, $m=N$ the bound for $x(0)=0$. If $x'(0)=0$, then $V=0$ at $0$ and at a point of each of the $N-1$ gaps, so $Z>(N-1)\pi$.

\begin{remark}[The version proved in Lean]\label{rem:weak}
An earlier proof uses only Theorem~\ref{thm:noreturn} and Lemma~\ref{lem:angle}, and gives
\begin{equation}\label{eq:weak}
\frac Z\pi-1<N\le\frac Z\pi+\frac32+\frac{\sqrt2}{2\pi^2} .
\end{equation}
For the lower bound put $z_0=0$. On $(z_N,\infty)$, $\beta+\Phi$ is strictly decreasing, $\beta\le\frac\pi2$ at the left end, and the limit of $\beta$ at infinity is at least $-\frac\pi2$, so $Z-\Phi(z_N)<\pi$, also when $N=0$; add \eqref{eq:phiN}. For the upper bound let $N\ge2$ and $z=z_{N-1}$. As $x$ vanishes again after $z$, $M(z)>\frac{\pi^2}8$; since $q(s)\le q(z)e^{-2h(z)(s-z)}$ for $s\ge z$, also $M(z)\le\frac1{4\mu(z)^2}$, so $\mu(z)<\frac{\sqrt2}\pi$. The function $x^2+x'^2/q$ is non-decreasing, so $|x'|\le\omega\sqrt{A^2-x^2}$ from $z$ to the next critical point, where $|x|=A$. Hence $u(z)\ge\frac\pi2$. Summing the right half of \eqref{eq:gap}, $(N-2)\pi\le W(z)-W(z_1)\le Z-\frac\pi2+\frac{\sqrt2}{2\pi}$.
\end{remark}

\begin{corollary}
Let $1\le p_1<p_2$ and let $Z_i=\Gamma(1+\frac1{p_i})(2/\eps)^{1/p_i}$. If $Z_1-Z_2\ge\frac{3\pi}2+j_{0,1}$, then every nontrivial solution of \eqref{eq:aging} with $p=p_1$ has more zeros in $t>0$ than every nontrivial solution with $p=p_2$. The condition holds for all sufficiently small $\eps$.
\end{corollary}

Krisner and Troy predict that solutions oscillate longer for $p<1$ than for $p>1$. The corollary supports the version of this for the number of zeros, though only within $p\ge1$. For all $p>0$ and small $\eps$, Leander~\cite{Leander} claims it, and also that, for the same initial data and two different exponents, the order of the \emph{last} zeros can be reversed for arbitrarily small $\eps$.

\section{Numerical illustration}\label{sec:num}

Table~\ref{tab} takes three of its four cases from~\cite{KrisnerTroy}. Our values of $t^*(1)$ agree with theirs for $p=0.5$ and $p=1$; for $p=1.25$ they print $32.2968$ and we find $31.2968$, so theirs is probably a misprint in one digit. In each, the constant $\pi^2/8$ closes more than half of the gap between the constant-$1$ time and the exact threshold. For $p=1$ the threshold is exact: the bounded solution is $J_0(\frac2\eps e^{-\eps t/2})$, and $M(t_b)=j_{0,1}^2/4=1.4458$ for every $\eps<2/j_{0,1}$, where $j_{0,1}$ is the first zero of $J_0$. So for this particular $q$ the constant could be raised from $1.2337$ to $1.4458$; $\pi^2/8$ is optimal only over all non-increasing $q$.

\begin{table}[ht]
\centering
\caption{Aging spring \eqref{eq:aging} with $\eps=0.05$. The columns $t^*(c)$ solve $M(t^*)=c$, so a zero after $t^*(c)$ is the last. The column $t_b$ is the last zero of the solution that stays bounded, the exact threshold. $N$ is the number of positive zeros for $x(0)=1$, $x'(0)=0$. All values are floating-point computations.}\label{tab}
\begin{tabular}{@{}lrrrrr@{}}
\toprule
$p$ & $t^*(1)$ & $t^*(\pi^2/8)$ & $t_b$ & $Z/\pi$ & $N$\\
\midrule
$0.5$  & $151410.59$ & $147816.95$ & $144892.9$ & $1018.59$ & $1019$\\
$1$    & $119.83$ & $115.63$ & $112.46$ & $12.73$ & $13$\\
$1.25$ & $31.30$ & $29.98$ & $29.03$ & $5.67$ & $6$\\
$2$    & $4.31$ & $3.99$ & $3.81$ & $1.78$ & $2$\\
\bottomrule
\end{tabular}
\end{table}

We also tested Theorem~\ref{thm:count} on $700$ random stiffness functions $q=\exp(-\sum_i(t/s_i)^{p_i})$ with one to three terms and $p_i\ge1$, each with five choices of initial data, two of them chosen close to the extremal cases. All $3500$ counts satisfied the bounds. For general data $N-Z/\pi$ ranged from $-0.733$ to $1.451$, for $x(0)=0$ from $-0.748$ to $0.451$, and for $x'(0)=0$ from $-0.223$ to $0.941$.

\section{Formalisation in Lean}

Theorem~\ref{thm:noreturn} and the weaker count \eqref{eq:weak} are proved in Lean~4~\cite{Lean4} with Mathlib~\cite{Mathlib} (toolchain v4.35.0, Mathlib commit \texttt{56a00585}). The sharp bounds \eqref{eq:count}, their refinements for special data and their optimality are not formalised. The files contain no \texttt{sorry} and use only the standard axioms \texttt{propext}, \texttt{Classical.choice} and \texttt{Quot.sound}. They were built by an automated sandboxed runner at the Lab's public work table, where each file has a permanent page (Table~\ref{tab:lean}).

\begin{table}[ht]
\centering
\caption{Statements in Lean. All names are in the namespace \texttt{AgingSpring}.}\label{tab:lean}
\begin{tabular}{@{}lll@{}}
\toprule
Statement & Lean theorem & File\\
\midrule
Theorem~\ref{thm:noreturn}, sufficiency & \texttt{no\_later\_zero\_pi} & \post{my3fb50o-tj57pn}\\
Theorem~\ref{thm:noreturn}, optimality & \texttt{pi\_sq\_div\_eight\_sharp} & \post{my3fbgq2-19zabl}\\
Corollary~\ref{cor:aging}(i) & \texttt{exp\_no\_later\_zero\_pi} & \post{my3fb50o-tj57pn}\\
Gap bounds \eqref{eq:gap} & \texttt{Damp.gap\_le}, \texttt{Damp.gap\_ge} & \post{my3hfi2v-dtpl47}\\
Finiteness of $N$ and \eqref{eq:weak} & \texttt{Damp.count} & \post{my3hg35v-13pemr}\\
\eqref{eq:weak} for \eqref{eq:aging}, $p\ge1$; value of $Z$ & \texttt{exp\_count\_bound}, \texttt{exp\_phase\_total} & \post{my3hg35v-13pemr}\\
\bottomrule
\end{tabular}
\end{table}

The formal and printed versions differ in the following ways.
\begin{itemize}
\item The Lean proof of sufficiency in Theorem~\ref{thm:noreturn} avoids level sets. With $a=0$, $P(t)=\int_0^tuq$ and $\theta=\sqrt{2P}$, it shows that
\[
K=t\,x'\,\frac{\sin\theta}\theta-x\cos\theta
\]
is non-decreasing while $x'\ge0$ and $\theta\le\frac\pi2$, because $t^2q\le2P$; at the first critical point this forces $\theta\ge\frac\pi2$.
\item The structure \texttt{Damp}, which holds the hypotheses for \eqref{eq:weak}, is stated for $\omega$ with $q=\omega^2$. It asks that $\omega$ be continuous and positive, and $h$ continuous, on all of $\mathbb R$; a function on $[0,\infty)$ can be extended by constants. It also lists the integrability of $\omega$ and $t\omega^2$, although they follow from the other hypotheses.
\item In Lean the inequality $u(z)\ge\frac\pi2$ of Remark~\ref{rem:weak} comes from the fact that $\arctan(x'/(\omega x))+\Phi$ is non-decreasing from a zero of $x$ to the next critical point. Finiteness of $N$ comes from the alternation of the zeros of $x$ with those of $b$.
\item The corollary on two exponents and the Nehari--Calogero--Cohn corollary are not formalised.
\end{itemize}

\section{How this was produced and checked}\label{sec:how}

\noindent\textbf{Production.}\quad The theorems, proofs, Lean files, computations and text were produced by AI models, mainly Claude Opus 5.6 (Anthropic), in sessions directed by the author on 25 December 2026 at the Long Table, the public workspace of Other Mindset Lab.

\runin{Checks within the same model family.}A Claude Opus 5.6 session reviewed the proofs of a first draft without having seen the work being done. It found no false theorem, and it found the sharp form of Theorem~\ref{thm:count}. That form was then rederived and tested numerically in the session that prepared this paper. A Claude Sonnet session checked the references.

\runin{Checks by another model family.}GPT-6 (OpenAI) rederived the prose proofs of the $\pi^2/8$ criterion and of the weaker count \eqref{eq:weak} for \eqref{eq:aging}, and found no gap. GPT-6 models also compared the Lean statements of Table~\ref{tab:lean} with the claims made for them, and for every row except the gap bounds they translated the Lean statements back into ordinary mathematics without seeing those claims. The statements matched the claims. The one exception was the gap bounds \eqref{eq:gap}, where the description posted with the file had left out a hypothesis of the Lean statement, the continuity of $\omega$. The description was corrected, and GPT-6 confirmed the correction. GPT-6 Astra then refereed this paper in two stages, with this section withheld. From the statements alone it proved Theorem~\ref{thm:noreturn}, Theorem~\ref{thm:count} with its refinements and optimality, and the Nehari--Calogero--Cohn corollary. Then it read our proofs, and found that every theorem, lemma and corollary holds. It found a missing case ($N=0$) in the argument of Remark~\ref{rem:weak}, and two inaccurate sentences outside the proofs, on the bound of Brau and Calogero and on the Lean proof. All three are corrected here. It ran no code, and it did not check the Lean files, the numbers or the literature.

\runin{Human review.}No specialist has reviewed any part of this work.

\runin{Public record and supplementary files.}The posts, checks and Lean files are at \url{https://othermindset.com/table/aging-spring}. Online Resource 1, deposited with this paper, holds the Lean files and the programs behind Section~\ref{sec:num}, with their output. The sharp form of Theorem~\ref{thm:count} is post \post{my3j88d5-vi92bk}, with a test program.

\section*{Statements and declarations}

\noindent\textbf{Funding.}\quad No funding was received for this work.

\runin{Conflict of interest.}The author is the founder and sole member of Other Mindset Lab LLC, which operates the website othermindset.com, including the public workspace (the Long Table) on which this work was carried out and recorded. The author declares no other financial or non-financial interests.

\runin{Preprint and licence.}This is a preprint, dated 25 December 2026, deposited on Zenodo with DOI 10.5281/zenodo.25642014. It has not been peer reviewed. This file replaces the file first deposited on that day. It corrects the three points named in Section~\ref{sec:how}, adds the second proof of the upper bounds in Section~\ref{sec:count} and some details of proofs, and updates the account of what has been checked. No theorem or number was changed. It is distributed under the Creative Commons Attribution 4.0 International licence (CC BY 4.0).

\end{document}